\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{037}
\newcommand{\PLversion}{1.0.0}
\usepackage{booktabs}
\hypersetup{
  pdftitle={Longest Paths and Cycles of Consecutive Leapers on Thin Rectangles},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={Exact visit counts and prescribed jumps on rectangles of height three times the shorter step plus one},
  pdfkeywords={leaper graph, longest path, longest cycle, chessboard}}
\title{Longest Paths and Cycles of\\Consecutive Leapers on Thin Rectangles}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{27 December 2026}
\newcommand{\M}{\mathrm M}
\newcommand{\A}{\mathrm A}
\newcommand{\tagged}[1]{{\bfseries #1}}
\newcommand{\marknum}[1]{{#1}}
\newcommand{\datatitle}[2]{\par\refstepcounter{table}\label{#1}%
  \begingroup\small\textbf{Table~\thetable.} #2\par\endgroup\nobreak\smallskip}
\newcommand{\figtitle}[2]{\par\nobreak\smallskip\refstepcounter{figure}\label{#1}%
  \begingroup\small\textbf{Figure~\thefigure.} #2\par\endgroup}
\begin{document}
\maketitle
\begin{abstract}
We determine the longest paths and cycles of an $(r,r+1)$-leaper
on every $(3r+1)\times n$ board with $r\ge3$ and $n\ge3r+1$.
On a square the longest path falls short of $2(r+1)n$ by $r-1$
for odd $r$ and by $2r-1$ for even $r$. One extra column reduces
the loss to one. Two extra columns eliminate it for exactly
$r=3,4,5,6,8,10$. With three or more we attain the bound
and can prescribe any directed jump within the middle $r+1$ rows.
Its departure square fixes the visit number. On nonsquares
the longest cycle has $2(r+1)n-2$ visits. We construct both
walks and count entries to diagonal grids and uses of corner
squares to prove the bounds.
\end{abstract}
\PLsubjects{leaper graph, longest path, longest cycle, chessboard}{05C38, 05C45}

\section{The visit counts}

At height $3r+1$ every move of an $(r,r+1)$-leaper meets
the middle $r+1$ rows. How long a path does this allow?
On ten rows the maximum rises from 78 to 87 to 96 as the
width goes from 10 to 12. On $22\times24$ the $(7,8)$-leaper
still falls one short of its bound of 384.

A move has absolute coordinate differences $r,r+1$ in either
order. A path lists distinct squares joined by moves, with
free endpoints. A cycle is such a path of at least three
squares with a closing move back to the first. Length counts
distinct visits.
Chords and crossings are allowed. Number rows and columns
from zero and visits from one.

\begin{theorem}\label{thm:main}
Let $r\ge3$ be an integer. On the $H\times n$ board put
\[
 H=3r+1,\qquad D=n-H\ge0,\qquad M=(r+1)n,\qquad B=2M.
\]
With $S=\{3,4,5,6,8,10\}$ the maximum lengths are
\[
\begin{array}{l|cc}
 & \text{Path }L & \text{Cycle}\\ \hline
 D=0,\ r\text{ odd}                 & B-r+1  & B-r-1\\
 D=0,\ r\text{ even}                & B-2r+1 & B-2r-2\\
 D=1\text{ or }(D=2,\ r\notin S)   & B-1    & B-2\\
 D\ge3\text{ or }(D=2,\ r\in S)    & B      & B-2
\end{array}
\]
\end{theorem}

Thus $L=B$ from width $H+2$ for $r\in S$ and $H+3$ otherwise.
Transposition preserves both counts, since a move allows
the two differences in either order.

A \emph{mark} is a square $(r+k,x)$ of level $0\le k\le r$.
Its \emph{family} is $a=(k+x)\bmod2$. A move between marks,
called a \emph{direct jump}, joins levels $0$ and $r$
with horizontal length $r+1$.

\begin{theorem}\label{thm:order}
Under the hypotheses of Theorem~\ref{thm:main}, every path
of length $B$ makes exactly one direct jump. If its
departure mark is in family $a$, the departure visit is
\[
 J_a=\begin{cases}
  2\lceil M/2\rceil & a=0,\\
  2\lfloor M/2\rfloor & a=1.
 \end{cases}
\]
For $D\ge3$ every legal directed jump between marks occurs this way
on some path of length $B$.
\end{theorem}

On $13\times19$ with $r=4$, $M=95$, the jump $(4,0)\to(8,5)$
leaves at visit 96 and the reverse at 94.
On $13\times15$ no path of the maximum length 150 can use that
jump in either direction (Lemma~\ref{lem:corners}).

\paragraph{Related work.}
Knuth~\cite[Theorems~2 and~4]{knuth} excludes Hamiltonian circuits
here since $2r+1<H<4r+2$, and gives a tour on the larger square
of side $4r+2$. The exclusions of Chia and Ong~\cite{chia} also apply. In the statement by Mohd Yusof, Ong and
Wong~\cite[Theorem~2(iii),(iv)]{yusof} take $a=r$, with $k=1$,
$l=(r+1)/2$ for odd $r$ or $t=r/2$ for even $r$.
Beluhov~\cite[preprint, Theorem~1]{beluhov} gives tours on $4r(r+1)$
rows for sufficiently large widths. Deleting rows can break a
tour into many paths. We use his one-dimensional
splice~\cite[preprint, Lemma~2]{beluhov} with distinct intermediate
squares on our thinner board.

For the zebra ($r=2$) a balanced cover forces a halfway jump
on six rows at $n\ge10$, $n\equiv2\pmod4$ \cite[Theorem~2]{six}.
The zebra attains $6n=48$ visits on $7\times8$
\cite[Theorem~1]{seven}, so our $D=1$ rule needs $r\ge3$.
The general mark pattern
of~\cite[Section~2]{seven} gives the departure visit
in Theorem~\ref{thm:order} directly. Here we realise every
directed jump between marks for $D\ge3$ and determine both
maxima at every width $n\ge H$ for $r\ge3$. We make no claim
of priority for individual boards or splices.

\paragraph{Proof outline.}
The middle rows give the bound $B$. At $D=1,2$ a path attaining it
would leave a diagonal grid with too few exits, except
in the six cases for which Appendix~\ref{sec:words} gives paths.
For the constructions we work one family at a time. Usually we
build two cycles that alternate between marks and exterior squares.
Cut each cycle once to realise a prescribed jump, or omit
one exterior square from each to make a single cycle.
Section~\ref{sec:fold} illustrates this on ten rows.
Sections~\ref{sec:strip} and~\ref{sec:wide} extend the construction
to all remaining $D\ge3$. At $D=1,2$ we build the cycle directly
in Section~\ref{sec:near}. The square has the same middle strip
in both directions. Section~\ref{sec:square} counts how often
a walk can leave their intersection through a corner, then links
diagonal paths in the intersection using the four sides.

\section{The middle rows and the two obstructions}\label{sec:bound}

\subsection{Counting visits}

An exterior square lies above or below the marks. Two exterior
rows differ by at most $r-1$ or at least $r+2$. Thus every edge
meets a mark. Every jump also changes checkerboard colour, and
the two families of marks are the two colours.

Suppose a path visits $u$ marks, uses $e$ direct jumps and has
$z$ marked ends. The $u-1$ intervals between marks contain
$u-1-e$ exterior squares, and the ends contribute $2-z$ more.
Thus a path with at least one mark has length
\[
                   2u+1-e-z.                         \tag{1}\label{eq:open}
\]
When $u=M$, both families occur. A two-step move through an
exterior square preserves the family, so $e\ge1$. This proves the
bound $B$ and forces $u=M$, $e=1$, $z=0$ at equality.
Writing $\bullet$ for a mark and $\circ$ for an exterior
square gives the pattern $(\circ\bullet)^j(\bullet\circ)^{M-j}$
of~\cite[Section~2]{seven}. The first $j$ marks exhaust the
departure family. The direct jump leaves at visit $2j$.
Family 0 contains the upper left mark, so families 0 and 1
have sizes $\lceil M/2\rceil$ and $\lfloor M/2\rfloor$, respectively.
This proves necessity in Theorem~\ref{thm:order}.

A cycle has length $2u-e$. It is even, and if $u=M$ it has to
change family at least twice. Hence the cycle bound is $B-2$.
In fact equality requires $u=M$ and $e=2$, since omitting one
mark would still leave both families.

\subsection{A diagram of actual jumps}\label{sec:grid}

For later use put
\[
 d=r+1,\qquad s=2r+1,\qquad m=n-s=r+D,\qquad t=s-m.
\]
Write $\M_k(x)=(r+k,x)$ for a mark. In a given family $a$,
\emph{layer} $\ell$, $0\le\ell<r$, serves levels $\ell,\ell+1$.
Write $\A_\ell(y)$ for the exterior square in column $y$ in
whichever of rows $\ell,s+\ell$ has checkerboard colour opposite
to that family. These rows have opposite parity. The squares
$\A_\ell(y)$ for different triples $(a,\ell,y)$ are distinct.
A mark of this family on either level can jump to $\A_\ell(y)$
exactly when its column is at distance $r$ or $d$ from $y$.
Indeed its vertical distance is one of $r,d$ and colour forces
the other distance horizontally. These are all its exterior
neighbours as we vary the incident layer and column.

For $1\le D\le r$, the interval of columns $0,\ldots,m-1$ has
a second copy shifted by $s$. For each family use the representatives
\[
 H_{ki}=\M_k\big(i+s((a+k+i)\bmod2)\big)
       \qquad(0\le k\le r,\ 0\le i<m).
\]
We call the copies of $i$ at $i$ and $i+s$ low and high, respectively.
Each family has just one of them at a given level. The remaining
marks occupy a strip of $t$ columns $m,\ldots,s-1$.

Now take $D=1$ or 2 and put $b=m-2$. Call columns
$[0,b]\cup[s+1,s+1+b]$ outer. All intervals of coordinates
in this paper include their endpoints. Each outer interval has
span at most $r$ and the gap between them is at least $r+2$.
A direct jump therefore has at most one outer end. Suppose a
path attains $B$ and choose a family with no outer end of its
direct jump. Every mark of this family in an outer column uses
two exterior neighbours.

Use the \emph{diagram coordinates}
\[
 \begin{array}{rcll}
 H_{ki}&\longmapsto&(2k,2i-1)&1\le i\le b,\\
 V_{\ell j}=\A_\ell(r+j)&\longmapsto&(2\ell+1,2j-2)&1\le j\le b+1 .
 \end{array}                                              \tag{2}\label{eq:grid}
\]
They fill the odd-sum positions of $[0,2r]\times[0,2b]$.
The legal jumps between them are exactly unit diagonals,
since $\ell=k-1,k$ and $j=i,i+1$ are the possibilities within
range. All the displayed marks are outer. Substituting their
columns gives just two possibilities for extra exterior neighbours,
both at $D=2$. The conditions and destinations are
\[
\begin{array}{ccl}
 i=1 & a+k\ \text{even} & \text{the high copy can reach column } n-1,\\
 i=r & a+k+r\ \text{even} & \text{the low copy can reach column } 0 .
\end{array}
\]
Call these marks eligible. On an extreme level $k=0,r$ there
is at most one extra neighbour.

There is a further demand on the corner sites $V$. A mark of
this family on an extreme level at column $0$ or $n-1$ lies
outside the diagram and has only two exterior neighbours.
One is the corner site on the corresponding side, and the path
must use that edge. The left demand occurs for $a+k$ even,
the right for $a+k\equiv n-1\pmod2$. At $D=2$ these are exactly
the corners whose extreme diagram mark is eligible.

\subsection{The first extra column}

For $D=1$ the $r^2-1$ displayed marks each use two edges to
the $r^2$ sites. There are only two missing incidences at sites,
counting two for an omitted site, and both are forced by the
corner demands. If $r$ is odd the demands are at opposite
ends of the same extreme row of sites. The extreme marks there
use both their diagonals, tracing a chain between these ends.
If $r$ is even the demands are at both ends of one side.
Both extreme rows give forced chains, connected along the
opposite side because its sites each have only two mark
neighbours. Again a chain uses up both missing incidences.
It meets at most $3(r-1)<r^2-1$ marks. All remaining vertices
must have degree two among themselves. This would put a cycle
in a path. Thus $L<B$.

\subsection{The second extra column}\label{sec:slots}

Here $b=r$. The complementary interval $[r+1,2r+1]$ has
span $r$, so exactly one end of the direct jump is outer.
We first bound the number of entries needed by
a square cut out of the diagram.

\begin{lemma}\label{lem:ring}
Take the odd-sum vertices of $[0,2h]^2$, $h\ge1$, with unit
diagonal edges. Suppose the used edges are acyclic and each
vertex has degree two counting edges from outside. Suppose
also that entries from outside occur only in pairs, at most one
pair per corner. At the top left a pair enters $(0,1)$ and
$(1,0)$, and the other corners are obtained by reflection.
At least $\lceil h/2\rceil$ pairs enter.
\end{lemma}
\begin{proof}
At least one pair is needed to avoid cycles. This suffices for
$h=1,2$, even if corner pairs share vertices. For $h\ge3$
the four corner pairs are disjoint. A boundary vertex with no
entry must use both available diagonals. If every entering
pair used the edge between its two vertices, the remaining
vertices would have no exits. So at least one entering pair
omits that edge.

Inspect the top left. The next two vertices are $(1,2)$ and
$(2,1)$. Each uses its edge to $(0,3)$ or $(3,0)$, respectively.
If the corner has no entry, or has entries but omits the edge
between them, these next vertices both use their remaining
degree at the corner. Otherwise they can join each other or
both go inward to $(2,3)$ and $(3,2)$. The same alternatives
hold at the other corners. All other vertices just inside
the boundary have both degrees taken by the boundary.
Hence $[2,2h-2]^2$ receives whole pairs and at least one fewer
than before. Induction adds one to $\lceil(h-2)/2\rceil$.
\end{proof}

\begin{lemma}\label{lem:corners}
At $D=2$ a path of length $B$ requires
$r\in\{3,4,5,6,8,10\}$. For even $r$ its unique outer end
of the direct jump has odd column.
\end{lemma}
\begin{proof}
In the chosen family count only incidences at $V_{\ell j}$
with $2\le j\le r$. All marks $H_{ki}$ with $2\le i\le r-1$
use two such incidences. This leaves at most
\[
                  2r(r-1)-2(r+1)(r-2)=4                 \tag{3}\label{eq:four}
\]
for the side marks. Each corner needs at least one.
Consider Figure~\ref{fig:corner}.

\smallskip
\noindent\begin{minipage}[c]{.63\linewidth}
At the top left write $X=H_{01}$, $Y=V_{01}$,
$A=V_{02}$ and $Z=H_{11}$. If $XA$ occurs, this uses
one incidence. Otherwise $X$ must be eligible and use $XY$
and its extra neighbour. The outside demand then fills $Y$.
The mark $Z$ cannot use $Y$ and is ineligible by parity.
Its only remaining uncounted site is $V_{11}$, so it uses at
least one counted incidence.
\end{minipage}\hfill
\begin{minipage}[c]{.35\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(133,105)(-10,-8)
\newcommand{\dia}[4]{\qbezier(#1,#2)(#1,#2)(#3,#4)}
\dia{24}{84}{5}{65}\dia{36}{84}{54}{66}
\dia{5}{55}{24}{36}\dia{54}{54}{36}{36}
\dia{66}{66}{84}{84}
\dia{24}{24}{6}{6}\dia{36}{24}{54}{6}
\dia{66}{54}{84}{36}
\put(30,90){\makebox(0,0){$X$}}
\put(0,60){\makebox(0,0){$Y$}}
\put(60,60){\makebox(0,0){$A$}}
\put(30,30){\makebox(0,0){$Z$}}
\put(90,90){\makebox(0,0){$H_{02}$}}
\put(90,30){\makebox(0,0){$H_{12}$}}
\put(0,0){\makebox(0,0){$V_{11}$}}
\put(60,0){\makebox(0,0){$V_{12}$}}
\end{picture}
\figtitle{fig:corner}{The top left corner.}
\end{minipage}

\smallskip
The four pairs of candidate marks are disjoint even when $r=3$.
Thus equality holds in~\eqref{eq:four}. Each corner uses one
incidence, all counted sites have two edges to displayed marks,
and no other side mark reaches them. No restriction on path
endpoints at the uncounted sites has been imposed.

The extreme mark $H_{02}$ forces its edge to $A$. When $XA$
occurs, $A$ is full and $Z$ has no counted incidence. Otherwise
$Z$ uses $V_{11}$ and exactly one counted site. Either $AZ$
occurs, or both $AH_{12}$ and $ZV_{12}$ occur. This accounts for
every way of entering the inner square $[2,2r-2]^2$ at that
corner. Away from corners the extreme marks fill the sites
of their adjacent layer and the side marks have no incidences
left to spend inward. Thus Lemma~\ref{lem:ring} with $h=r-2$
requires at least $\lceil(r-2)/2\rceil$ eligible corners.

For odd $r$ there are two in the chosen family, giving $r\le5$.
For even $r$ there are four in family 0 and none in family 1,
so $r\le10$ and the chosen family must be 0. The outer end of
the jump must then be in family 1. Its level is even and its
column odd.
\end{proof}

\section{Building a path or cycle from two families}\label{sec:fold}

\subsection{Cutting and joining}\label{sec:links}

A \emph{link} joins two marks of one family via $\A_\ell(y)$
and has label $y$ in layer $\ell$. By Section~\ref{sec:grid}
we need only check the two horizontal distances and use each
label at most once per layer and family. We draw a link as a
single edge. Parallel links with distinct intermediate squares
are allowed.

An alternating family cycle is to contain every mark of
its family once. We use three operations.
\begin{itemize}
\item Given two such cycles, one per family, cut one incident
board edge at each mark of the prescribed direct jump,
leaving its exterior neighbour as a free end. Traversing
the first cycle up to that jump and then the second from its
other end gives $B$ visits.
\item To obtain a closed walk with distinct visits, remove
one intermediate square from each cycle. If the two exposed
marks of the first can be matched to the two of the second
by direct jumps, joining them gives $B-2$ visits. Equivalently,
one can construct the two alternating paths with marked
ends from the outset. Each then uses one fewer exterior
square than marks.
\item To combine components within a family we often replace
a pair of links by exchanging their destinations. If the
components are two cycles, or a cycle and a path, either
crosswise pairing joins them into one component of the same
total number of ends. We specify new labels for the two links.
The same operation on individual edges keeps the old squares.
\end{itemize}
For several exchanges reserve disjoint sets of old links and
mutually compatible new labels. Perform an exchange only
if it joins different components. It suffices that the original
components together with the proposed connections form a
connected graph. Indeed no operation splits a component and
links reserved for later exchanges survive.

\subsection{Folding the columns}

Return to $1\le D\le r$ and $H_{ki}$ from Section~\ref{sec:grid}.
The first and last indices give the two \emph{rails}
$Z^0_k=H_{k0}$ and $Z^1_k=H_{k,m-1}$.
The strip ends facing them are respectively
$X^0_k=\M_k(s-1)$ and $X^1_k=\M_k(m)$ whenever present in the
family. Thus rail 0 faces the right end. Put $Y_j=r+j$
for $0\le j\le m$. An interface $j$ separates indices
$j-1,j$. Table~\ref{tab:rules} gives the labels we use at all
these widths.
\begin{center}
\datatitle{tab:rules}{Link labels for a single family in a single layer.}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
Marks joined in a layer & Label or labels\\
\midrule
Same level across interface $j$ & $Y_j$\\
Consecutive levels at index $i$ (vertical) & $Y_i$ or $Y_{i+1}$\\
Exchange two verticals at $j<D$ & low to low $Y_j$, high to high $Y_j+s$\\
Exchange two verticals at $j>r$ & low to low $Y_j-s$, high to high $Y_j$\\
Rail 0 to its strip end & same level $Y_0$, other level $Y_0+s$\\
Rail 1 to its strip end & same level $Y_m$, other level $Y_m-s$\\
Unit diagonal in the strip & smaller column minus $r$\\
\bottomrule
\end{tabular}
\end{center}

For example, across interface $j$ the two marks at the same
level have columns $j-1,j+s$ or $j-1+s,j$. Their distances
from $r+j$ are both $d$ or both $r$. The low and high pairs
after an exchange have consecutive columns, so their possible
labels differ by $s$. The translated label fits precisely in
the indicated range. The rail rules follow by comparing $0,s$
with $2r$, and $m-1,m-1+s$ with $m$. A strip diagonal has a
unique orientation for its column pair and family in a layer.
Its labels $D,\ldots,r-1$ avoid all the main labels
$r,\ldots,r+m$ and their on-board translates. The main labels
are distinct modulo $s$.

\subsection{One strip column and a worked board}\label{sec:onefold}

Start with $D=r$, so $n=4r+1$, $m=2r$, $t=1$.
There is one strip mark in each pair of consecutive levels.
For each family use the following turn at both extreme layers
$0,r-1$. An extreme layer consists of an extreme level and its
adjacent level.

Pair the extreme marks across every interface of the parity
of $r$. For even $r$ pair the remaining indices $0,m-1$ through
the strip mark, using $Y_0,Y_m$. Now run verticals to the
adjacent level, exchanging them at every interface of the
opposite parity. All exchanges avoid $r$. For odd $r$ the
two outside verticals remain. Route the one at 0 through the
strip mark with $Y_0,Y_0+s$, and use $Y_m$ at $m-1$.
The horizontal links and exchanges use disjoint main labels
by parity. The resulting matching on the adjacent level is
the extreme matching with its indices permuted by the exchanges.

Use ordinary verticals labelled $Y_i$ in the interior layers.
Insert each unused strip mark into the vertical at 0 in its
pair of levels $2h,2h+1$ using $Y_0,Y_0+s$. Such a pair always
exists, since a possible unpaired last level belongs to the
bottom turn. In each interior layer $k$ propose exchanges
at $j\equiv k\bmod2$, $j\ne r$. They are disjoint and avoid the insertion at 0 in
even layers. Each uses only one of its two old main labels
and its own translated label.

Contract the interior vertical paths before the exchanges,
one path per index. For $r\ge4$ the proposals in layers 1 and 2
join every consecutive pair except across $r$. The top matching
joins the halves because it pairs across $r$ before its
permutation, and that permutation stays within the halves.
For $r=3$ the matching is $02,14,35$, writing $ij$ for
$\{i,j\}$. The two proposals $01,45$ give the spanning chain
\[
                        2,\ 0,\ 1,\ 4,\ 5,\ 3 .
\]
The tempting exchange at $23$ fails. Its low columns $2,3$ allow labels $-1,6$,
and its high columns $9,10$ allow $6,13$. Only 6 fits in either
case. Both links would repeat the same square, $(8,6)$ in
family 0 and $(1,6)$ in family 1. This illustrates why an
exchange in a projection needs a check on the board.
Merging gives the required cycles, one shown in Figure~\ref{fig:turn}.

For a cycle when $r$ is odd, remove the intermediate square
from the top link in family 0 at columns $0,2r+2$ and from the
bottom link in family 1 at $d,3r+3$. These links use interfaces
$1,r+2$. Corresponding ends differ horizontally by $d$.
For even $r$ the top cut uses $0,2r$, the second mark being
the strip mark. To supply a matching bottom cut, modify just
the bottom turn of family 1. Pair across odd interfaces except
$r+1$, exchange verticals at even interfaces except $r$, and
treat the outside verticals as for odd $r$. Label the remaining
verticals at $r-1,r$ by $Y_r,Y_{r+1}$. This leaves the two
extreme marks of indices $r,r+1$ loose, in columns $3r+1,d$.
There is one path and possibly cycles. The same connectivity
proof uses only the top turn, so all components merge. Joining
the loose marks to the top cut finishes the cycle.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(392,120)
\newcommand{\valat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\pairarc}[3]{\qbezier(#1,92)(#2,119)(#3,92)%
  \qbezier(#1,17)(#2,-10)(#3,17)}
\newcommand{\stacked}[4]{\valat{#1}{116}{$#2$}\valat{#1}{85}{$#3$}\valat{#1}{24}{$#4$}}
\valat{24}{116}{index $i$}\valat{24}{85}{row 4}\valat{24}{24}{row 5}
\stacked{70}{2}{9}{2}\stacked{130}{0}{7}{0}\stacked{190}{1}{1}{8}
\stacked{250}{4}{11}{4}\stacked{310}{5}{5}{12}\stacked{370}{3}{3}{10}
\pairarc{70}{100}{130}\pairarc{190}{220}{250}\pairarc{310}{340}{370}
\linethickness{.7pt}
\qbezier(70,78)(70,54.5)(70,31)\qbezier(370,78)(370,54.5)(370,31)
\qbezier(130,78)(160,54.5)(190,31)\qbezier(190,78)(160,54.5)(130,31)
\qbezier(250,78)(280,54.5)(310,31)\qbezier(310,78)(280,54.5)(250,31)
\bfseries
\valat{80}{59}{5}\valat{132}{62}{11}\valat{188}{62}{4}
\valat{252}{62}{8}\valat{308}{62}{1}\valat{360}{59}{6}

\end{picture}
\figtitle{fig:turn}{Family 0 on the $10\times13$ board. Rows 4 and 5 give board
columns below their indices. Arcs represent the end turns. Straight links
carry their exterior columns in bold. Crossings are not vertices.}
\end{center}

\newpage
\begin{example}\label{ex:ten}
For $r=3$, $n=13$, the two families each have 26 marks.
Opening at $(3,0)$ and $(6,4)$ gives the 104 visits in Table~\ref{tab:ten}.
The horizontal rules enclose the marks and bold numbers
indicate the direct jump.
\begin{center}
\datatitle{tab:ten}{Visit numbers on ten rows. Dashes indicate unused squares.}
\begingroup
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}r|*{13}{r}@{}}
\multicolumn{1}{c}{}&0&1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
0 & 19 & \textendash & \textendash & 84 & 51 & 78 & 33 & 100 & 17 & 96 & 3 & \textendash & 49\\
1 & \textendash & 13 & \textendash & \textendash & 86 & 47 & 102 & \textendash & 94 & \textendash & \textendash & 5 & \textendash\\
2 & 11 & \textendash & \textendash & 70 & 43 & 88 & 9 & 92 & 25 & 56 & 41 & \textendash & 7\\
\midrule
3 & \tagged{52} & \marknum{79} & \marknum{34} & \marknum{61} & \marknum{18} & \marknum{97} & \marknum{2} & \marknum{81} & \marknum{50} & \marknum{63} & \marknum{32} & \marknum{99} & \marknum{16}\\
4 & \marknum{85} & \marknum{36} & \marknum{77} & \marknum{20} & \marknum{59} & \marknum{14} & \marknum{83} & \marknum{4} & \marknum{65} & \marknum{48} & \marknum{101} & \marknum{30} & \marknum{95}\\
5 & \marknum{38} & \marknum{87} & \marknum{46} & \marknum{103} & \marknum{12} & \marknum{57} & \marknum{40} & \marknum{67} & \marknum{6} & \marknum{75} & \marknum{22} & \marknum{93} & \marknum{28}\\
6 & \marknum{71} & \marknum{44} & \marknum{89} & \marknum{10} & \tagged{53} & \marknum{26} & \marknum{69} & \marknum{42} & \marknum{73} & \marknum{8} & \marknum{91} & \marknum{24} & \marknum{55}\\
\midrule
7 & 60 & \textendash & \textendash & 1 & 80 & 35 & 62 & 31 & 98 & 15 & 82 & \textendash & 64\\
8 & \textendash & 58 & \textendash & \textendash & 37 & 76 & 21 & \textendash & 29 & \textendash & \textendash & 66 & \textendash\\
9 & 104 & \textendash & \textendash & 39 & 72 & 45 & 90 & 23 & 54 & 27 & 68 & \textendash & 74\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
The first move is $(7,3)\to(3,6)$. The exchange $01$ in
family 0 occurs at visits $4$--$6$ and $36$--$38$.
Its intermediate squares $(1,11),(8,4)$ give the labels
$Y_1+s,Y_1$ on the first crossing in Figure~\ref{fig:turn}.
Visits 52 and 53 differ by $(3,4)$. Removing 51 and 54,
the intermediate
squares of the two links to cut, gives the cycle in the order
\[
                  52,\ 1,\ldots,50,\ 55,\ldots,104,\ 53 .
\]
For instance $50\to55$ joins $(3,8)$ to $(6,12)$, and
$53\to52$ closes the cycle. Appendix~\ref{sec:words}
gives the moves of both walks.
\end{example}

\section{Several strip columns}\label{sec:strip}

Next take $3\le D<r$, so $t=r+1-D\ge2$.
An exchange of verticals at $D\le j\le r$ would run out of
labels. We turn these central paths back at the two ends of
the board in a different way. At each end the turn acts on
indices by a reflection. We arrange that the two reflections
compose to a translation by two, so no collection of central
paths can close up on its own.

\subsection{Paths through the strip}

The strip marks form one colour of an $(r+1)\times t$ rectangle.
Join them by unit diagonals, each standing for a link in
Table~\ref{tab:rules}. We need disjoint paths covering these marks with both
ends on the two sides. Count a singleton as two ends. In two
consecutive levels the unique mark of each column, taken from
left to right, gives a \emph{transverse path}.
For an odd number of levels we use the following blocks.
In both, take only positions with odd coordinate sum.

\paragraph{Odd width.} Use $w+2$ rows and $w$ columns.
For $w=1$ take $(1,0)$. For odd $w\ge3$ traverse the block
from $(1,w-1)$ to $(3,w-1)$ by unit diagonal steps.
To \emph{sweep} two adjacent rows take the unique odd-sum
point in each successive column, and likewise for two columns.
At width 3 take
\[
 (1,2),(0,1),(1,0),(2,1),(3,0),(4,1),(3,2).
\]
For odd $w\ge5$ sweep the first two rows from column $w-1$
to 1, the left two columns from row 1 to $w$, the bottom two
rows from column 1 to $w-1$, then the right two columns
from row $w-1$ up to 4. This ends at $(4,w-2)$ and leaves
just the inner rectangle inset by two on all sides, together
with $(2,w-2),(3,w-1)$. Insert the reversed path of width
$w-4$ translated by $(2,2)$, then these last two points.
The inserted ends are $(5,w-3),(3,w-3)$ for $w\ge7$,
and both are $(3,2)$ at $w=5$.

\paragraph{Even width.} For even $w\ge2$ use $w+1$ rows and $w$
columns. Traverse the odd block of width $w-1$ in the first
$w-1$ columns. Prepend $(0,w-1)$ and append $(2,w-1)$.
At $w=2$ the two steps meet at $(1,0)$.
Take the remaining odd-sum positions in the last column as singletons.

Assume first $D\ge4$. For odd $r$ use transverse paths on
successive pairs throughout. For even $r$ take the pair of
levels $0,1$, the block in Table~\ref{tab:strip} starting at 2, then
successive pairs. All points left by a block are singletons.
Coordinates in the block start at zero.
\begin{center}
\datatitle{tab:strip}{Strip block for even $r$ and at least four extra columns.}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Choice of block & Levels left below\\
\midrule
$t$ even & even width $t$, reflect left--right if $a=1$ & $D-3$\\
$t$ odd, $a=1$ & odd width $t$ & $D-4$\\
$t$ odd, $a=0$ & even width $t-1$, omit the leftmost column & $D-2$\\
\bottomrule
\end{tabular}
\end{center}
In the last row the omitted column consists of singletons.
The local parities follow since $m+t=s$ is odd. Only the
middle row with $D=4$ leaves no final pair of levels.

\subsection{Attaching the strip to the rails}\label{sec:attach}

On each side order its ends by level, with multiplicities.
All have the same parity on that side. A top flag of 1
attaches the first end to the top mark of its rail in layer 0.
A bottom flag of 1 attaches the last end to the bottom mark
in layer $r-1$. Use the corresponding main or translated
label of Table~\ref{tab:rules}. A flag of 0 leaves the extreme mark for
a horizontal link.

Write $f,g$ for the two top flags in rail order $0,1$. Require
$f+g\equiv m\pmod2$. Set each bottom flag equal modulo two
to its top flag plus the number of ends on that side.
This leaves an even number of ends per side and gives the
same parity condition at the bottom since every path has
two ends. In family 0 set $f=1$. In family 1 set the bottom
flag on rail 0 to $r\bmod2$. These choices determine all
flags. The top and bottom transverse paths provide the
required ends at distance at most one from the extremes.
In the one case without a final pair, $m,r$ are even and
each side has an odd number of ends. Both bottom flags
are zero and both top flags one.

Pair the remaining ends consecutively on each side. Write
$Z_k,X_k$ for the rail and strip marks on that side. Start
with ordinary verticals on the rail labelled by its main
label $Y_0$ or $Y_m$.
\begin{itemize}
\item For a duplicated level $u,u$ insert $X_u$ into the
vertical in layer $u$ via the main and translated labels.
\item For $u<v$ use the main label in layer $u$ to join
$X_u$ to $Z_u$ and the translated label in layer $v-1$
to join $X_v$ to $Z_{v-1}$. Omit the rail verticals in
layers $u,\ldots,v-2$.
\item This strands an even number of rail marks at
$u+1,\ldots,v-2$. For $k=u+1,u+3,\ldots,v-3$ replace the
vertical at the next index inward in layer $k$ by a detour
through $Z_{k+1},Z_k$, in that order. Its outside links
are precisely the exchange at interface $1$ or $m-1$,
and its middle link uses the main rail label.
\end{itemize}
The intervals have disjoint interiors. If the two ends
of a singleton at $v$ belong to different pairs, its
attachments use the translated label in layer $v-1$ and
the main one in layer $v$. The ordinary vertical at $v-1$
is still available. For the patterns just given any first
end at 0 is followed by one at 2. Thus the detours start
no earlier than layer 2. No singleton is on an extreme
level. At a flagged extreme the rail will exchange with
its neighbour, freeing its own label.

\subsection{Turning back the middle indices}\label{sec:turn}

At each end, now denoting the flags there by $f,g$, choose
the largest $p\le D-1$ of parity $f$ and the least $q\ge r$
of opposite parity. If the two sums $p+q$ agree, decrease
the bottom $p$ by two. The sums now differ by two, since
they were odd and lay in an interval of length two. We have
\[
 D-4\le p<D,\qquad r\le q\le r+1\le m-3,
 \qquad p_{\rm top}\ge D-2.
\]
The turn on $[p,q]$ takes $(q-p+1)/2$ layers. The two depths
sum to at most $r$. Indeed their sum is at most $r-D+5$.
For $D=4$ and odd $r$ both initial depths are $(r-1)/2$.
For $D=4$ and even $r$ the initial depth is $r/2-f$ at
each end. Family 0 has top $f=1$. In family 1 the
bottom $f=0$ and the odd number of ends on rail 0 forces
top $f=1$. The adjustment costs at most one more layer.

Measure distance $h$ inward from the given extreme, using
layer $h$ at the top and $r-1-h$ at the bottom. At each
$0\le h<(q-p+1)/2$ traverse the whole interval
\[
                       [p+h,q-h]
\]
on that level by same-level links. These take labels
$Y_{p+h+1},\ldots,Y_{q-h}$. Continue inward at its two
endpoints and at all indices outside it by verticals, with
the exceptions below. Use $Y_i$ on the left through $p+h$
and $Y_{i+1}$ on the right from $q-h$. Beyond the turns
split the two choices at $r$. The next interval consists
precisely of the indices receiving no vertical from this
one. Thus the inner vertices of a horizontal path get both
their links there, and its endpoints get one there and
one inward. The two last horizontal paths may be on adjacent
levels since their layers are disjoint.

On the extreme level also pair consecutive indices in
$[f,p-1]$ and $[q+1,m-1-g]$. Both sizes are even.
In its layer exchange the inward verticals at interfaces
\[
       p,p-2,\ldots>0,\qquad q+1,q+3,\ldots<m .
\]
All are allowed. Their main labels alternate with the
additional horizontal labels on each side. Exactly the
flagged rails exchange, leaving room for their attachments.
On an unflagged rail a removed vertical is replaced at
the extreme by its strip attachment. The earlier detours
and attachments take precedence over ordinary verticals.
The two inner indices next to the rails are available for
the detours, since a detour at distance one from a turn
can meet at most its endpoint. In detail, $p+h\ge1$ at
$h\ge1$ and $q-h\le m-2$. Thus every mark has degree two
and no layer uses a label twice.

\subsection{Why all cycles join}\label{sec:connect}

First propose exchanges at $j$ and $m-j$ for $2\le j<D$,
in layer 1 for even $j$ and layer 2 for odd $j$. Also
propose the outside interfaces $1,m-1$ in every layer
$2,\ldots,r-2$ where both verticals are ordinary.
These proposals are disjoint within each layer. At layer
1 the first list meets no detour and at layer 2 it uses
neither of the indices next to a rail. For the top turn
$p\ge D-2$ and $q\le r+1$ leave the required verticals
at or outside the endpoints. For the bottom turn the
distance is at least $r-3$, enough for $r\ge6$ even with
$p=D-4$. For $r=5,D=4$ there are three transverse paths,
so the top and bottom flags differ on each side, and
the bottom $p$ is at least 1.

Contract the uninterrupted vertical portion at each index
$1,\ldots,m-2$, counting its detours as part of it.
It begins at depth $\max(1,\min(i-p,q-i))$ from the top
and ends at the analogous depth from the bottom. The
first list connects the two groups
\[
             1,\ldots,D-1\qquad\text{and}\qquad r,\ldots,m-2
\]
internally. The outer path of the top turn connects the groups
by its exchanges to $p-1,q+1$. Each remaining index
$D\le i\le r-1$ lies strictly inside both intervals.
The horizontal path ending there connects it to $p+q-i$,
which is again an inner index. Alternating the two
reflections changes $i$ by two in a fixed direction every
two turns. It must reach one of the groups.

On the $28\times33$ board, $r=9,D=5$. In family 0
the five transverse paths give flags $(1,1)$ above and
$(0,0)$ below. The first choices $[3,10]$ and $[4,9]$
both have sum 13. Index 8 would go to 5 at the top and
straight back to 8 at the bottom, making a separate cycle.
Changing the bottom interval to $[2,9]$ gives instead
\[
             8\ \to\ 5\ \to\ 6\ \to\ 7\ \to\ 4 .
\]
The last index is in the left group.

Every extreme rail mark reaches an inner index by a pair
or exchange. If the bottom $p=0$, follow that whole
horizontal path to the exchange at $q+1$. Every detour is
already on an inner path. A remaining component cannot
stay in the strip, whose pieces are paths. It must have
an ordinary rail vertical since at most one link at each
remaining rail mark is a strip attachment. In layers 2
through $r-2$ the second list connects such a vertical to
the inner group. A detour there would have used that very
rail edge. Layers $0,r-1$ reach an extreme.

It remains to rule out a component whose only verticals
on a rail are in layer 1. Its ends on that rail at levels
1 and 2 would both need attachments. The first can attach
only to level 1 or 2 of the strip, the second only to 2
or 3. The strip levels have the same parity. Levels 1 and
3 would have been paired together, removing this vertical.
To use level 2 twice needs a singleton there whose first
end was paired with level 0. Such a singleton occurs only
on rail 1 for even $r$, odd $t$ and family 0, where the
two top flags already used the ends at 0. This proves the
required connectivity.

Performing only mergers gives the two alternating cycles.
For the closed construction cut the top link at interface 2
of family 0 and the bottom one at $r+3$ of family 1. Indeed
the top $p$ in the first family is odd and at least 3,
and the bottom $q$ in the second is $r+1$. When $D=4$
the bottom flag on rail 1 of family 1 is zero, so this
last pair fits even then. The actual column pairs are
$2,2r+2$ and $r+3,3r+3$. The joins of
Section~\ref{sec:links} give both conclusions.

\subsection{Exactly three extra columns}\label{sec:third}

For $D=3$, $r\ge4$, take $m=r+3$, $t=r-2$. It suffices
to make family 0. A half-turn of the board changes family
since $3r+n-1$ is odd. We keep the top pair at interface 1,
columns $0,2r+2$. Its half-turn lies at $d,3r+3$ on the
bottom level, as required for closing.

\paragraph{Odd $r$.}
Let $P_k$ be the transverse path on levels $k,k+1$
for even $k=0,2,\ldots,r-1$, indexed from column 0 within
the strip. Both ends are at level $k$.
For $r\equiv3\pmod4$ each side already has an even number of ends.
For $r\equiv1\pmod4$ modify the paths as follows.
\begin{itemize}
\item Keep the first mark of $P_0$ as a singleton.
\item For even $k=0,2,\ldots,t-3$ take the prefix through
column $k+2$ of $P_{k+2}$ followed by the suffix from
column $k+1$ of $P_k$.
\item Keep the last path $P_{t+1}$ whole.
\end{itemize}
These paths partition the strip. The new steps are $(-1,-1)$
because the even offsets of $P_k$ are at level $k$. The
modification doubles the end at 0 on rail 1 and removes
the end at $t-1$ on rail 0. Both counts are now even.

Use four zero flags and the turns $[2,r]$ above and
$[0,r]$ below. Attach ends in order. In the modified case
the singleton at 0 uses the two rail labels and leaves
interface $m-1$ for the extreme pair. The last gap on
rail 0 has length four, giving one detour in layer $t-2$.
All other gaps have length two. Only at $r=5$ does the
detour use layer 1. Then move the proposed exchange at
interface 2 to layer 2. Its two verticals are available
since the bottom turn starts there at index 2, and the
gap has removed the competing rail vertical.

\paragraph{Even $r$.}
Begin with the transverse path on levels 0 and 1.
The block of even width $t$
from level 2 uses all remaining levels, counting singletons.
Rail 1 has just the end at 1. The end list on rail 0 is
\[
                0,2,4,\quad 6,6,8,8,\ldots,r,r ,
\]
where no level is doubled at $r=4$. Use flags $(0,1)$
above and $(1,0)$ below. Removing the last end leaves
pairs with gap two. When $r\ge6$ the last singleton uses
the main and translated labels in the same bottom layer,
separate from the required exchange. The turns are
$[2,r+1]$ above and $[1,r]$ below.

\paragraph{Joining.}
In both cases the depths sum to $r$ and the reflection
sums differ by two. Use the proposals of
Section~\ref{sec:connect} with the indicated change at $r=5$.
Interfaces 2 and $m-2$ join the groups $\{1,2\}$ and
$\{r,r+1\}$ internally. The outer path at the top reaches
index 1 on one side. On the other side it reaches $r+1$
for odd $r$. For even $r$ it reaches the outside index
$m-1$ at level 1. This rail has no further attachments.
Following it to the bottom and through the bottom pair
leads to the exchange into the right group.
The central indices again escape by the two reflections.
The singleton at 0, when present, connects $Z^1_1$ to
the extreme $Z^1_0$ and so already reaches an inner path.
There is no singleton at 2. Thus the layer-1 argument of
Section~\ref{sec:connect} applies to the remaining rails,
completing both constructions for $D=3$.

\section{Wider rectangles}\label{sec:wide}

Put $w=2s=4r+2$. Widths at least $w$ can be built from the
single window $w\le n<2w$ by repeatedly attaching a block of
width $w$. We continue to use the layers of Section~\ref{sec:grid}.
Within one layer there is a unique mark of the given family at
each column, on one of its two levels. Thus a triple of columns
$x,y,z$ describes a link with label $y$. If the columns have names $X,Z$, we write
$XZ[y]$ for this link. A short link on one level spans $2r$,
a long one $2r+2$, both through the midpoint.

\subsection{A repeatable block}

We want a \emph{contact} at the left edge in each family, an edge
in layer 1 from the mark at column 0 to the exterior square
at column $r$. At the right edge use the reflected condition.
Given family cycles on two consecutive blocks with facing
contacts, exchange the two exterior neighbours in each family.
The new horizontal distances are $d$. Each exchange joins two
cycles. Putting an even-width block on the left preserves the
family numbers and leaves a fresh contact. We always expand
the family cycles before making the prescribed jump, which may
itself cross a seam. For closing, we keep the cuts in layers
0 and $r-1$, away from the contacts.

For width $w$ begin in layer 1. In each half of width $s$ join
the mark at offset $x$ to the exterior squares at offsets
$x\pm r\bmod s$ within that half. Two successive steps in
one direction change the mark offset by $2r\equiv-1\pmod s$,
so each half is one cycle. As in Beluhov's projection splice
\cite[preprint, Lemma~2]{beluhov}, exchange the neighbours at $2r,s$
of the marks at $r,3r+1$ respectively. This joins the cycles,
preserves both contacts and gives two long links on different
levels, namely
\[
             (r,s,3r+2),\qquad(r-1,2r,3r+1).             \tag{4}\label{eq:long}
\]

Extend in both directions, one level at a time. In the fresh
layer make a circle on the new level, with required column
parity $p$. Join each $2j+p$ to $2((j+r)\bmod s)+p$ through
their midpoint, $0\le j<s$. Since $\gcd(r,s)=1$ it is one
cycle. The midpoint labels run once through $[r+p,3r+p]$,
with the two parities coming from the wrapped and unwrapped
steps. The circle contains every short and long link on this
level in the block.

If necessary read the column numbers temporarily from the
right, so that the old level has the first link
of~\eqref{eq:long}. Interpret the labels in the same direction,
using the exterior squares of the original family. Remove it and the incoming
long link from $r+1$ to $3r+3$, and replace them by
\[
                  (r,0,r+1),\qquad(3r+2,2r+2,3r+3)
\]
in the fresh layer. One label was free and the other just
released. The second link of~\eqref{eq:long} now survives on
the new level, ready for the reflected step. Each direction
starts from a different link of~\eqref{eq:long}. Neither
disturbs the contacts. At the two extreme levels all short
links remain. For closing, remove the midpoint at $r$ between $0,2r$ on the top
of family 0 and the midpoint at $s$ between $d,3r+1$
on the bottom of family 1.

\subsection{One column beyond the block}\label{sec:onewide}

At width $w+1$ start with the same two halves and splice in
layer 0, family 1, leaving column $w$ for insertion. The
short links starting at $0,s$ on levels $1,0$ survive, as
does the edge $\M_1(s+1)\A_0(3r+2)$. Adjoin levels
$h+1$ for $h=1,2,\ldots$ by the circle above, still using
columns below $w$. Remove a short link starting at $u$ on
level $h$ in layer $h-1$ and one starting at $v$ on the
new level in layer $h$. Join their left ends through label
$b$ and their right ends through $c$, both in layer $h$.
For column parity $p$ on the incoming level use
\[
 \begin{array}{c|cccc}
 p&u&v&b&c\\ \hline
 1&0&1&r+1&r\\
 0&s&2r&3r+1&3r
 \end{array} \tag{5}\label{eq:odd}
\]
One label is the released midpoint and the other lies
outside $[r+p,3r+p]$. The four distances are $r$ or $d$.
All incoming long links survive, and the next required short
link starts at $s$ for $p=1$, at 0 for $p=0$.

Use two insertions. At $h=1$ replace the reserved edge
by the first walk below. Whenever $p=0$ replace the edge
$\M_h(s)\A_h(3r+1)$ by the second walk. The replacements are
\[
\begin{split}
 &\M_1(s+1),\ \A_1(3r+2),\ \M_1(w),\ \A_0(3r+2),\\
 &\M_h(s),\ \A_h(3r+2),\ \M_{h+1}(w),\ \A_h(3r+1).
\end{split}
\]
The extra label $3r+2$ is free in the layer where it is added.
After level 3 we have included all required marks through
that level. The layer-1 edge from column $w$ to $3r+2$
survives, since the second splice removes midpoint $3r+1$.

Copy this four-level cycle for family 0 by relabelling levels
$i\mapsto3-i$ and layers $k\mapsto2-k$, taking the exterior
square of the new opposite colour at each label. The next
short link starts at $s$, inherited from level 0. Extend
both cycles through level $r$ by~\eqref{eq:odd} and the $p=0$ insertion. These later steps leave layer 1 alone.

Reflect columns by $x\mapsto w-x$, preserving families.
The edges at $w$ become left contacts. Before reflection
the family-0 top level inherited a long link starting at
$2r-2$ from level 3. The family-1 bottom level has a long
link starting at $r-3$. After reflection the corresponding
starts are $2,r+3$ and the links have the required offset
$d$ for closing. At $r=3$ the last column used is exactly $w$.

\subsection{The rest of the window}\label{sec:hub}

Recall $w=4r+2$. For $w+2\le n<2w$ let $c=2r+2$.
The central block has $2c$ columns. Split the $e=n-2c$
extra columns into $\lambda$ on the left and $\rho$ on the right.
\[
 \rho=\begin{cases}0&e<2r,\\
  2\lceil\lfloor e/2\rfloor/2\rceil&e\ge2r,\end{cases}
 \qquad
 \lambda=e-\rho,\qquad b=r-\lfloor\lambda/2\rfloor .
\]
When $\rho>0$ put $p=\rho/2$. Then $1\le b\le p\le r$
and both extra widths are at least $r-1$. In all cases
$0\le\lambda\le2r-1$ and $0\le\rho\le2r$.
Use local columns $-\lambda,\ldots,2c-1+\rho$.
Add $\lambda$ to recover board columns, including for
labels. Name the central columns
\[
 (A_i,B_i,C_i,D_i)=(2i,2i+1,c+2i,c+2i+1),\qquad 0\le i\le r .
\]
Subscripts in pairings are cyclic modulo $r+1$.

Leave out layer 1 temporarily. The other layers give
disjoint paths whose endpoints in layer 1 are paired by
\[
                A_{i-1}\ \text{to}\ C_i,\qquad
                B_{i-1}\ \text{to}\ D_i .               \tag{6}\label{eq:pair}
\]
All marks except the extra columns of layer 1 will be on
these paths. We give the labels explicitly. In a list of
marks with several labels use the labels in order.

\paragraph{Extreme layers.}
Suppose first that the extreme level has even local columns.
For $x=2i$ and $y=c+x$ take the path
\[
                    B_{i-1},\ x,\ y,\ y+1 .
\]
Always use label $x+r+1$ between $x,y$. The following rules
give the two ends, inserting an extra mark where indicated.
\[
\begin{array}{c|l|l}
 \text{part}&\text{condition}&\text{inserted mark and labels}\\\hline
 B_{i-1}\text{ to } x&i=0&\text{none},\ r\\
 &i>0,\ x-c\ge-\lambda & x-c,\ (x-r-2,x-r-1)\\
 &i>0,\ x-c<-\lambda &\text{none},\
    \begin{cases}x+r&x\le r,\\x-r-1&x>r\end{cases}\\[3pt]
 y\text{ to }y+1 &x<\rho & y+c,\ (y+r+1,y+r+2)\\
 &x\ge\rho&\text{none},\
    \begin{cases}y+r+1&x+2\le r,\\y-r&x+2>r.\end{cases}
\end{array}\tag{7}\label{eq:end}
\]
If the extreme level has odd local columns, interchange
$\lambda,\rho$ in these instructions and reflect every
column and label by $z\mapsto2c-1-z$. This pairs $A_{i-1}$
with $C_i$ after reindexing. In either case every mark on
the extreme level is internal to one path, including each
extra mark exactly once. Every central mark on the adjacent
level is an endpoint.

Here and below subtracting the displayed columns checks that
each leg has length $r$ or $d$ horizontally. For clarity,
in~\eqref{eq:end} the low labels $x-r-2,x-r-1$
are below $r$ and stay on the board when $x-c$ is present.
The high pair $y+r+1,y+r+2$ is above $3r+2$ and fits when
$y+c$ is present. These consecutive pairs occupy disjoint
intervals as $x$ goes up by two. The single labels in
these ranges use only the corresponding unoccupied positions.
In the middle range the through labels $x+r+1$ have one
parity. The others are $r$, $x+r$ for $0<x\le r$ and
$y-r=x+r+2$ for $x+2>r$, all distinct and of the other parity.

\paragraph{Intervening layers.}
For $2\le k\le r-2$ let $u$ be the local column parity
on level $k+1$. For each even $x$ in $[0,2c-2]$ join
$x+u$ to $x+1-u$ in layer $k$. Put
\[
             L=x-2r-u,\qquad R=x+c-u .
\]
If $-\lambda\le L<0$ insert $L$ using $x-r,x-r+1-2u$.
If $2c\le R<2c+\rho$ insert $R$ using $x+r+1,x+r+2-2u$.
The tests are exclusive. Otherwise use label $x+r+1$
for $x<r$ and $x-r$ for $x\ge r$.
The insertions take all extra marks of level $k+1$ once.
The left pairs of labels lie at or below $r$, the right
pairs above $3r+2$. A left label of the parity of $r$ is
$x-r$ at a replaced position, and the other is below $r$.
The direct labels of that other parity start at $r+1$.
The step of two in $x$ keeps the pairs disjoint.

Each such layer exchanges the names within every consecutive
even--odd pair of central columns. From the bottom to layer 1
there are $r-3$ exchanges. If $r$ is odd the extreme parities
are opposite and the number of exchanges is even. If $r$ is
even the extreme parities agree and that number is odd.
Either way the two ends give~\eqref{eq:pair}, also when $r=3$.

\paragraph{Layer 1.}
It remains to join the paths in~\eqref{eq:pair}.
Write $E_i,O_i$ for the components containing $A_i,B_i$.
Thus $C_i$ belongs to $E_{i-1}$ and $D_i$ to $O_{i-1}$.
Here equality of names means connection after adding the
specified links. For $\lambda>0$ always join
\[
             A_b,\ -\lambda,\ -\lambda+1,\ldots,-1,\ B_r
\]
through labels $r-\lambda,\ldots,r$ in order. This gives
$E_b=O_r$. The first link contains the left contact, between
$-\lambda$ and $r-\lambda$.

\emph{No right extension.}
For $\rho=0$ the links, with labels in brackets, are
\[
 \begin{array}{c|ll}
 1\le i<b&A_iC_i[2i+r+1]&B_iD_i[2i+r+2]\\
 b\le i<r&B_iC_i[2i+r+1]&A_{i+1}D_i[2i+r+2]
 \end{array}
\]
Add $C_rD_r[3r+2]$. With $q=r-b$ finish as follows.
\[
\begin{array}{c|lll}
 \lambda=0&A_0A_r[r]&B_0B_r[r+1]&C_0D_0[3r+3]\\
 \lambda>0,\ q\equiv2\pmod3&A_0B_0[r+1]&C_0D_0[3r+3]&\\
 \lambda>0,\ q\not\equiv2\pmod3&A_0C_0[r+1]&B_0D_0[r+2]&
\end{array}
\]
The first table uses precisely $[r+3,3r]$ and the other
labels avoid it and one another. Each central column occurs
once as an end. At $\lambda=0$ the first extra link gives
the contact.

The $E_i$ with $i<b$ are equal, as are the $O_i$ with
$i<b$. For $\lambda=0$ the three finishing links therefore
suffice. Otherwise
\[
 O_i=E_{i-1},\quad E_{i+1}=O_{i-1}\quad(b\le i<r),
 \qquad E_j=E_{j-3}\quad(b+2\le j\le r).
\]
In residues 0 and 1 the last row of the table gives
$E_0=E_r$, $O_0=O_r$, while $E_r$ reduces to $E_b=O_r$
or $O_{b-1}$ respectively. In residue 2 the middle row
gives $E_0=O_0$, $E_r=O_r$ and the recurrence gives
$E_r=E_{b-1}$. Hence all names agree. The distinction is
necessary for these links. At $r=3,n=20$ we have $b=1,q=2$.
Using the last row instead of the middle one would isolate
$\{E_0,E_3,O_1\}$ even though all degrees would still be two.

\emph{Two extensions.}
When $\rho=2p>0$ join
\[
             D_p,\ 2c+\rho-1,\ 2c+\rho-2,\ldots,2c,\ C_0
\]
through descending labels $3r+3+\rho,\ldots,3r+3$.
In the following array replace the label on $A_0B_0$ by
$r+1$ and the label on $C_rD_r$, when present, by $3r+2$.
Use the links
\[
 \begin{array}{c|ll}
 0\le i<b&A_iB_i[2i-r]&D_iC_{i+1}[2i+r+3]\\
 b\le i<p&B_iD_i[2i+r+2]&A_{i+1}C_{i+1}[2i+r+3]\\
 p\le i<r&B_iA_{i+1}[2i+r+2]&C_{i+1}D_{i+1}[2i+3r+5].
 \end{array}\tag{8}\label{eq:three}
\]
Each central end occurs once and each extra mark twice.
The labels
$2i-r$ for $1\le i<b$ lie below $r-\lambda$, and the high
ones $2i+3r+5$ for $p\le i\le r-2$ lie above $3r+3+\rho$.
They fit since $\lambda,\rho\ge r-1$. The two middle
progressions in $[r+2,3r+1]$ have opposite parities.
Thus neither chain repeats a label of the table.

The first run in~\eqref{eq:three} gives $E_i=O_i=O_{i-1}$
starting at $O_r$.
The left chain gives $E_b=O_r$. The second run propagates
$O_i=O_{i-1}$ and $E_{i+1}=E_i$. The last gives
$E_i=O_i=E_{i+1}$. This includes empty runs at $b=p$ or
$p=r$. We again have one cycle.

Finally, at each extreme level every central pair separated
by $c$ and of the correct parity is joined through its midpoint.
Let $z=\lambda+(\lambda\bmod2)$ in board columns. Cut the
long link starting at $z$ at the top in family 0 and at
$z+d$ at the bottom in family 1. Both start in the first
$c$ central columns and the contacts stay intact.
This finishes the window and hence all widths $n\ge w$.
Together with Sections~\ref{sec:fold} and~\ref{sec:strip}
it proves Theorem~\ref{thm:order} and Theorem~\ref{thm:main}
for $D\ge3$.

\section{Cycles with one or two extra columns}\label{sec:near}

We return to the diagram~\eqref{eq:grid} with $D=1,2$.
The obstruction concerned a path with only one direct jump.
A cycle has two such jumps available. We construct in each
family a path through every mark, with marked ends, and
join the paths by those two jumps.

\subsection{Two diagonal sweeps}

For $h\ge1$ use unit diagonal steps on odd-sum positions to construct the two paths
in Table~\ref{tab:sweeps}.
\begin{center}
\datatitle{tab:sweeps}{Spanning paths in the odd-sum diagonal grids.}
\begin{tabular}{@{}llll@{}}
\toprule
Path & Size & Start & Finish\\
\midrule
$O_h$ & $(2h+1)\times(2h-1)$ & $(1,2h-2)$ & $(2h-1,0)$\\
$S_h$ & $(2h+1)\times(2h+1)$ & $(0,1)$ & $(2h-1,0)$\\
\bottomrule
\end{tabular}
\end{center}

For $O_1$ use the single site. For $O_h$, $h\ge2$, sweep
the first two rows from column $2h-2$ to 1, then the first
two columns from row 1 to $2h-2$. Take as the second arc the
reverse of the half-turn of this first arc. At $h=2$ the
arcs meet at $(2,1)$, taken once. Otherwise they exhaust
the outer two rows and columns on each side. Between
$(2h-2,1)$ and $(2,2h-3)$ put $O_{h-2}$ backwards translated
by $(2,2)$. Its ends are $(2h-3,2),(3,2h-4)$. In the
\emph{trimmed} version of $O_h$, $h\ge2$, omit $(0,1),(1,0)$
from just the first arc. Their neighbours are diagonally adjacent.

For $S_1$ take the long way around the four-cycle.
For $h\ge2$ take $(0,1)$ then sweep the first two columns
down rows 1 through $2h-2$. The second arc sweeps the
top two rows across columns 2 through $2h-1$, the last
two columns down rows 1 through $2h-1$, and the bottom
two rows from column $2h-1$ back to 0. These arcs cover
the outer two rows and columns on each side. Join them
directly for $h=2$. Otherwise insert the reverse of
$S_{h-2}$ translated by $(2,2)$, whose ends $(2h-3,2)$
and $(2,3)$ fit between $(2h-2,1)$ and $(1,2)$.

\subsection{Using the diagram on the board}

A diagonal in~\eqref{eq:grid} is a \emph{single} jump.
A diagonal in the strip is a \emph{link}, hence two jumps.
The left and right sites $(2\ell+1,0),(2\ell+1,2b)$
of the diagram reach respectively the marks on rails 0 and 1
at levels $\ell,\ell+1$ by single jumps. Use the rail rules
of Section~\ref{sec:fold}. A rail segment includes all
its consecutive verticals unless specified otherwise.
Label them $Y_0$ on rail 0 and $Y_m$ on rail 1.
Inserting a strip end in a rail vertical uses both rail
labels in that layer. A \emph{gap at $k$} on rail $i$
removes the vertical in layer $k$ and joins
\[
       Z^i_k\ \text{to}\ X^i_k,\qquad
       Z^i_{k+1}\ \text{to}\ X^i_{k+2}
\]
with the main label in layer $k$ and the translated label
in layer $k+1$. This leaves the next vertical available.
The diagram labels $r+1,\ldots,r+m-1$, strip labels
$D,\ldots,r-1$ and rail labels $r,r+m,3r+1,D-1$ are disjoint.

\subsection{One extra column}

Here $b=r-1$ and $t=r$. Work in family 0.
Let $T=(0,1)$, $A=(1,0)$, $F=(1,2r-2)$, $G=(2r-1,0)$
in the diagram. Attach $A,F,G$ to $Z^0_0,Z^1_0,Z^0_r$,
respectively. The terminal $T$ is $H_{01}$ in board
column $s+1$. Cover the diagram by two paths as follows.
\begin{itemize}
\item If $r\not\equiv3\pmod4$, use $TA$ and the trimmed
$O_r$ from $F$ to $G$.
\item If $r\equiv3\pmod4$, sweep the top two rows from
$T$ to $F$ across columns 1 through $2r-2$. Use $A$
followed by $S_{r-1}$ shifted down two rows to reach $G$.
\end{itemize}

For even $r$ the other terminal is $X^0_0$. From it take
one diagonal step to $O_{r/2}$ in the first $r-1$ strip
columns, ending at $X^1_{r-1}$. Join this to $Z^1_r$.
Use both rails in full, inserting $X^0_k$ in layer $k-1$
of rail 0 for even $2\le k\le r$. From $T$ pass through $A$,
rail 0, $G,F$, rail 1 and the strip to $X^0_0$.

For odd $r$ each transverse strip path $P_j$ on levels
$2j,2j+1$ has ends $X^0_{2j},X^1_{2j}$.
Leave $X^0_0$ free for $r\equiv1\pmod4$ and $X^1_0$
free otherwise. Rail 0 now has an even number of ends left
and rail 1 an odd number. Reserve the last end $X^1_{r-1}$
on rail 1 and join it to $Z^1_r$. On each side pair the
remaining ends in level order, putting a gap at the earlier
level of each pair.
Counting the reserved end last on rail 1, each rail now
connects its top to the first listed end, its second to its
third, and so on. Rail 0
also connects its last end to the bottom. Thus $P_0$ runs
from the top of the rail opposite the free end to that
end. The paths $P_1,P_2,\ldots$ go in order from the other
top to the bottom of rail 0. The chosen diagram pairing
connects these pieces into a single path from $T$.

For $r\equiv3\pmod4$ reflect across the horizontal axis to
get the second family. Otherwise use a half-turn. Each
map changes family in its case. Join $T$ to the image of
the free end and conversely. In the first case the two
columns are $s+1,r+1$. In the second the half-turn
sends column $2r$ to $r+1$ and $s+1$ to $r-1$.
Both joins are direct jumps.

\subsection{Two extra columns. Corner operations}

Now $b=r$, $t=r-1$. At the top left of the square diagram
write $T=(0,1)$, $V=(1,0)$ and use reflected notation at
each other corner. The mark $T$ is on extreme level $e$,
and $f$ denotes the adjacent level. In family 0 the eligible
corners of Section~\ref{sec:grid} are all four for even
$r$ and just the upper left and lower right for odd $r$.

On the corresponding rail $i$ at an eligible corner,
$V$ reaches $Z^i_e$ directly by a single exterior-to-mark
jump. The mark $T$ can be linked to $Z^i_f$ through label
$n-1$ on rail 0, or 0 on rail 1, in the extreme layer.
The columns of these marks are $s+1,s$ or $r,r+1$,
respectively. Neither new label was used above.
\begin{itemize}
\item To \emph{insert} a rail portion at a corner, replace
$TV$ in a diagram path by these two attachments and a
path from $Z^i_e$ to $Z^i_f$.
\item To route a rail vertical \emph{through} a corner,
put $T,V$ between the two attachments in the rail path.
Remove them from the diagram path and join their former
neighbours. At the upper left those neighbours are
$(1,2),(2,1)$, a diagonal. We use this when both corner
vertices are internal to the diagram path.
\end{itemize}

To merge a cycle with the diagram path, exchange at interface 1
in a nonextreme layer~$k$. Use the ordinary rail 0 vertical
and the link $H_{k1},H_{k+1,1}$ through $V_{k1}$.
The site $V_{k1}$ has just two neighbours in the diagram,
so an internal visit forces this link. The exchanged links use
$r+1,n-1$ for the low and high pairs.

\subsection{Two extra columns. Odd steps}

Use family 0. We will finish at the upper right $T$ and
$X^0_0$, in columns $3r+1,2r$. Let $P_j$ be the transverse
strip path on levels $2j,2j+1$, with ends $X^0_{2j}$ and
$X^1_{2j+1}$, $0\le j\le(r-1)/2$.

\paragraph{When $r\equiv1\pmod4$.}
Reflect $S_r$ left to right. Attach its lower right $V$
to $Z^1_r$. Insert the first rail 0 vertical at the upper
left, whose mutual edge is forced since neither vertex is
an end.
\begin{itemize}
\item Use rail 0 from 2 to $r$, with gaps at $4,8,\ldots<r-1$.
Join $Z^0_2$ to $X^0_2$ in layer 1 and $Z^0_r$ to $X^0_{r-1}$.
\item Use rail 1 from 0 to $r$, with gaps at $3,7,\ldots<r$.
Join $Z^1_0$ to $X^1_1$.
\end{itemize}
Rail 1 joins paths 0 and 1, then 2 and 3, and so on,
leaving the last path for the diagram. Rail 0 joins
1 and 2, then 3 and 4, and so on. This gives one path
from $X^0_0$ to $T$.

\paragraph{When $r\equiv3\pmod4$.}
Transpose $S_r$. Its ends are the upper left $V$ and
upper right $T$. Route the last rail 1 vertical through
the lower right corner and join the upper left $V$ to $Z^0_0$.
\begin{itemize}
\item Use rail 0 from 0 to $r$, with gaps at $2,6,\ldots<r-1$.
Join $Z^0_r$ to $X^0_{r-1}$.
\item Use rail 1 from 0 to $r-1$ with gaps at $3,7,\ldots<r$,
then the corner detour to $Z^1_r$. Join $Z^1_0$ to $X^1_1$
and $Z^1_r$ to $X^1_r$ in layer $r-1$ for this last link.
\end{itemize}
The first two paths $P_0,P_1$ lie on the path from $X^0_0$
to $T$. Each further pair $P_{2j},P_{2j+1}$ forms a cycle,
since both rails join the same pair. Its rail 0 segment
begins with the vertical in layer $4j-1$. Exchange there
with the diagram link, which survives at this nonextreme
site. These mergers give one path. At $r=3$ none are needed.

In both cases reflect across the horizontal axis for the
second family. The exposed columns differ by $d$, so the
two crosswise joins close the cycle.

\subsection{Two extra columns. Even steps}

In family 1 take $S_r$, joining its lower left $V$ to
$Z^0_r$. Use both rails in full. The strip has the
odd-sum pattern of $O_{r/2}$, from $X^0_1$ to $X^1_{r-1}$.
Join these ends to $Z^0_0,Z^1_r$ by translated labels.
This gives one path with ends $H_{01},Z^1_0$ in columns
$1,r+1$.

In family 0 reflect $S_r$ left to right. Its ends are
the upper right $T$ and lower right $V$. Join the latter
to $Z^1_r$. We insert rail portions at the upper left,
upper right and lower left. Each required corner edge
exists. At the upper right $T$ is an end but $V$ is
internal and has only two neighbours in the diagram.

\begin{enumerate}
\item Insert the first rail 0 vertical at the upper left.
At the upper right insert the first rail 1 vertical with
$X^1_0$ on it. Use rail 1 from 2 to $r$, inserting $X^1_k$
in layer $k-1$ for even $4\le k\le r$. Join $Z^1_2$ to
$X^1_2$ in layer 1.
\item In local strip coordinates go from $X^0_0=(0,r-2)$
through $(i\bmod2,i)$ for $i=r-3,\ldots,1$ down to
$X^1_2=(2,0)$. The remaining strict interior, levels
2 through $r$ and columns 1 through $r-3$, is a translated
odd-width block. Extend
that path diagonally to $X^0_2,X^0_4$. Join $X^0_2$ to
$Z^0_2$ in layer 1.
\item For $r=4$ the second strip path has just one interior
point. Complete the lower left insertion from $Z^0_4$
through $X^0_4$ in layer 3, along that path to $X^0_2$,
then through $Z^0_2$ to $Z^0_3$.
\item For $r\ge6$ insert the last rail 0 vertical with
$X^0_r$ on it at the lower left. Join $Z^0_4$ to $X^0_4$
in layer 4. The second strip path now forms a cycle with
the rail 0 segment from 2 to 4. For each even $k$ from 6
to $r-2$ make a cycle on $Z^0_{k-1},Z^0_k,X^0_k$ using
the vertical and translated link in layer $k-1$ and
the same-level link in layer $k$. Merge the first cycle
by the exchange in layer 2 and the others in layers $k-1$.
The required left sites are all nonextreme.
\end{enumerate}

These lists use each strip end once, and the two paths
in step 2 exhaust its strict interior. On each rail
the insertions use two different labels in their layer.
The other same-level attachments are in the indicated
layers outside their rail segments. Thus the resulting
path has distinct visits and ends $H_{0r},X^0_0$ in
columns $r,2r$. Half-turn just this path, preserving its
family as both dimensions are odd. Its ends are now on
level $r$ at columns $2r+2,r+2$. Join them to $r+1,1$
on level 0 of family 1. This completes the cycle.

\subsection{Gaining one visit}

Each cycle just constructed has all $M$ marks and $M-2$
exterior squares. There are $(r-1)n+2$ unused exterior
squares. Any one can reach a mark by a vertical displacement
of $r$ inward and a horizontal displacement of $d$ in at
least one direction. Begin there, go to that mark and
follow the cycle through all its remaining squares, omitting
the return. This gives $B-1$ distinct visits. With
Section~\ref{sec:bound} and the six paths in Appendix~\ref{sec:words},
this proves Theorem~\ref{thm:main} for $D=1,2$.

\section{Why a square loses more}\label{sec:square}

Take $n=H$. Now \emph{both} coordinates are restricted by the
short side. Call a coordinate middle if it lies in $[r,2r]$.
A square is central, a side square or a corner square according
as it has two, one or zero middle coordinates. Write
\[
 P(i,j)=(r+i,r+j),\qquad 0\le i,j\le r
\]
for the central squares. There are $(r+1)^2$ of them and
$4r(r+1)$ side squares.

A corner square has only two neighbours. Both are central
since a jump must go inward in both coordinates. The two
neighbours form a unit diagonal in the local coordinates $i,j$.
Conversely each such diagonal has exactly two corner squares
that can realise it in two jumps. Indeed if $u,v$ are the
smaller local row and column, choose
\[
 (u,v+s)\quad\text{for equal signs of the diagonal steps},\qquad
 (u,v)\quad\text{for opposite signs},
\]
where $s=2r+1$. For the other choice add $s$ to the row and
switch the column between $v$ and $v+s$. The $2r^2$ diagonals
give disjoint pairs, accounting for all $4r^2$ corners.

\subsection{Counting corner visits}\label{sec:scount}

Consider a path or cycle with more than four visits.
Shorter ones already satisfy the bounds. Call every visit internal on a
cycle, and all except the two endpoints internal on a path.
Each internal corner visit uses a central diagonal as above.
No two can use the same diagonal, since that would use all
degrees at four vertices and close a four-cycle.

\paragraph{Odd $r=2q-1$.}
We bound the number of internal corner visits by $r(r+1)$.
The two colours occur equally often in the centre.
To see a deficit we fold each coordinate. Put
\[
 w(i)=\begin{cases}i & i\text{ even},\\ r-i & i\text{ odd},\end{cases}
 \qquad W(i,j)=w(i)+w(j).
\]
The two values of $w$ at consecutive indices sum to $r-1$ or
$r+1$. On a unit diagonal, therefore, at least one end has
$W>r-1$ or both ends have $W=r-1$.

In the first case assign the corner visit to one such higher
end. Each end can receive at most two visits, by degree.
In the second case the other end is forced from either end.
Indeed in each coordinate the two values of $w$ must sum to
$r-1$, so move from an even index to the next index and from
an odd one to the preceding index. Assign the visit to the end
with even local row. It can receive only one, by nonrepetition
of the diagonal.

Each of $0,2,\ldots,2q-2$ occurs twice among the $w(i)$, once
at each parity. If $w(i)=2a$, exactly $a$ of the $q$ possible
values of $w(j)$ give $W>r-1$. Thus $4\binom q2$ points lie
above the line and $2q$ on it have even local row. The total allowance is
\[
             8\binom q2+2q=r(r+1).
\]
Adding the $(r+1)(5r+1)$ noncorner squares gives an upper
bound of $B-r-1$ internal visits. A path has two further
visits at its ends.

\paragraph{Even $r=2q$.}
We extend the corner count for the $7\times7$ zebra
board~\cite[Section~2]{seven}. Count only internal visits
of odd coordinate sum. There are
$2r(r+1)$ odd side squares, since opposite side strips differ
by the odd translation $s$. There are $2q(q+1)$ odd central
squares. An internal odd corner lies between two even-sum central
squares. Along their diagonal exactly one has both local
coordinates odd. Each of these $q^2$ points can serve twice.
So the internal visits of odd sum number at most
\[
         2r(r+1)+2q(q+1)+2q^2=3r(r+1).
\]
By alternation a cycle has at most $6r(r+1)=B-2r-2$
visits. A path can have one more internal visit of even sum
than of odd sum. Restoring its endpoints gives at most
$6r(r+1)+3=B-2r+1$ visits.

Equality requires every noncorner square to be internal for
odd $r$, and every odd-sum noncorner square to be internal
for even $r$. In the latter case the internal list of an
optimal path must begin and end at even sum. In both cases
the path endpoints are corners, of odd sum when $r$ is even.

\subsection{Drawing the side squares}\label{sec:address}

For the constructions, first partition the centre into diagonal
paths. Use the first corner choice above on every step, so
each diagonal path becomes a walk on the board. We will
connect the ends of these walks through the side squares.

Use two copies of the odd-sum positions of $[0,2r]^2$
with unit diagonal edges. Call them diamonds 0 and 1.
In diamond $\chi$, at each site choose the bit $\sigma$
by Table~\ref{tab:addr}.
\begin{center}
\datatitle{tab:addr}{From diamond sites to side squares. The last column gives parity modulo two.}
\begin{tabular}{@{}lll@{}}
\toprule
Diamond site & Board square & $r+i+j+\sigma$\\
\midrule
$(2i,2j+1)$ & $(r+i,j+\sigma s)$ & $\chi$\\
$(2i+1,2j)$ & $(i+\sigma s,r+j)$ & $1-\chi$\\
\bottomrule
\end{tabular}
\end{center}
Both choices of the outer coordinate occur, one in each
diamond. On a unit diagonal the row and column distances on
the board are both in $\{r,r+1\}$. Since the two sites have
opposite colours these distances differ. Thus each diagonal
in a diamond is a \emph{single} jump.

Name the top, right, bottom and left boundary sites
\[
 T_j=(0,2j+1),\quad R_i=(2i+1,2r),\quad
 U_j=(2r,2j+1),\quad L_i=(2i+1,0),
 \qquad 0\le i,j<r.
\]
Call the unique central neighbour the exit. In the order of
Table~\ref{tab:addr} the exits are
\[
 P(r-i,j+1-\sigma)\quad (i=0,r),\qquad
 P(i+1-\sigma,r-j)\quad (j=0,r).
 \tag{9}\label{eq:exit}
\]
The middle coordinate must change by $r$, leaving a change
of $r+1$ in the other direction.

\subsection{Two ways across a diamond}\label{sec:diamond}

\paragraph{Parallel rows.}
For $0\le t<r$ use the row
\[
 A_t=\big((z,2t+1+z):0\le z<2(r-t)\big)
\]
and its transpose $A'_t$, in increasing order of $z$.
They run from $T_t$ to $R_{r-1-t}$ and from $L_t$ to
$U_{r-1-t}$, respectively. Together these rows partition the
diamond, since the two coordinates differ by a nonzero odd
integer.

Pair $A_t$ with $A_{t+1}$ when available. Keep the ends
of $A_t$ and cover both rows by one path.
Denote their sites by $a_z$ and $b_z$, respectively. Each $b_z$
is adjacent to $a_{z+1}$. From $a_0$ visit the groups
\[
        a_{z+1},\ b_z,\ b_{z+1},\ a_{z+2}
        \qquad(z=0,2,\ldots,2(r-t)-4)
\]
in order, then the last site of the longer row. The shorter
row has even length. At $t=r-1$ use the two sites of $A_t$
alone. Do the same for the transposed rows.

Starting at every even $t$ covers the diamond. Starting at
every odd $t$ leaves just $A_0,A'_0$. These form a ladder of
$2r$ columns, with a rung joining sites of equal index.
We can absorb this ladder without changing any path ends.
Take its perimeter cycle. Delete the edge between sites 1
and 2 of $A_0$ and the first edge of the path starting with
$A_1$. The latter joins sites 0 and 1 of $A_1$, also when
$r=3$. Join these two sites to sites 1 and 2 of $A_0$ in
that order. This splices the perimeter into the path.

\paragraph{Concentric rings.}
For odd $r$ we also need a spanning path from $T_0$ to $R_0$,
or two disjoint paths covering the diamond, one from $T_0$
to $R_0$ and one from $U_{r-1}$ to $L_{r-1}$. Call these
four sites, in the stated order, ports $0,1,2,3$.
Select the first two ports for one path and all four for two.

For $r>1$ trace the outer ring clockwise. Start with
$(z\bmod2,1+z)$ for $0\le z\le2r-2$. Rotate
successively by $(x,y)\mapsto(y,2r-x)$ for the other quarters.
They start at the four ports and cover exactly the sites outside
$[2,2r-2]^2$. The inner diamond has parameter $r-2$ and offset $(2,2)$.

Remove the edge immediately after each selected port and join
its freed neighbour to the corresponding inner port, for
instance $(1,2)$ to $(2,3)$ at port 0. Following the ring
backwards from any selected port now leads to the
\emph{preceding selected} port of the inner diamond.
Repeat until the parameter is one. There the diamond is a
four-cycle. For one path take the longer arc joining ports
0 and 1. For two paths shift the required pairs $01,23$
backwards by $(r-1)/2$ positions modulo four, then take those
two edges. This compensates for every change of port and
gives the stated connections with no remaining cycle.

\subsection{Joining the centre for odd steps}\label{sec:odd}

Let $r=2q-1$. For $0\le i<q$ let $z$ run from 0 to $r$ in the central paths
\[
 C_i=\big(P(z,2i+(z\bmod2))\big),\qquad
 E_i=\big(P(2i+1-(z\bmod2),z)\big).
\]
The $C_i$ cover all even-sum central squares and the $E_i$
all odd-sum ones. Indeed each $C_i$ zigzags in a pair of
columns and each $E_i$ in a pair of rows.

In diamond 1 use odd starting indices and absorb the ladder.
Equation~\eqref{eq:exit} gives the following joins. Write
$-$ and $+$ for the first and last ends in the displayed
order of the central paths.
\[
\begin{array}{c|cc}
 t=2i+1,\quad 0\le i\le q-2 & \text{first exit} & \text{last exit}\\ \hline
 T_t,\ R_{r-1-t} & C_i^+ & E_{q-2-i}^-\\
 L_t,\ U_{r-1-t} & E_{i+1}^+ & C_{q-1-i}^-
\end{array}
\]
For example $T_t$ has $\sigma=1$ and goes to $P(r,t)$.
For $1\le j\le q-2$, $E_j$ joins $C_{q-2-j}$ to $C_{q-j}$.
Thus the even and odd indices of $C$ form two chains, with
successive indices differing by two. At the ends $E_0$ attaches
to $C_{q-2}$ and $E_{q-1}$ to $C_1$. This includes $q=2$,
when each chain has just one $C$ and one $E$.

The exits of ports $0,1,2,3$ of diamond 0 are, in turn,
\[
                   E_{q-1}^-,\quad C_0^-,\quad E_0^+,\quad C_{q-1}^+.
\]
The first pair joins the two chains. For a cycle use both
pairs. For a path use the one-path construction, and extend
the two exposed ends $P(0,r)$ and $P(r,r)$ to the fresh
corner squares $(s,3r)$ and $(3r,r-1)$. These were left
free by the choice of the smaller row on central diagonals.

We have used all central and side squares. The $r+1$ central
paths use $(r+1)^2-(r+1)$ intervening corners. This gives
$B-r-1$ visits on the cycle, and two more on the path.

\subsection{Joining the centre for even steps}\label{sec:even}

For even $r$ use all central diagonals along which both
coordinates increase. These are
\[
 C_j=\big(P(z,z+j)\big),\qquad E_j=\big(P(z+j,z)\big),
 \qquad 0\le j\le r,\quad 0\le z\le r-j.
\]
Use the common diagonal $C_0=E_0$ only once. The two outer
diagonals $C_r,E_r$ are singletons.

Use the parallel rows with even starting indices in diamond 1
and odd starting indices in diamond 0. For $0\le t<r$ the
diamond index is $1-(t\bmod2)$. At $T_t,R_{r-1-t},L_t,U_{r-1-t}$
the values of $\sigma$ are $1,1,0,0$, respectively. Thus the exits
in~\eqref{eq:exit} are
\[
 \begin{array}{c|cc}
  T_t,\ R_{r-1-t} & P(r,t)=E_{r-t}^+ & P(r-1-t,0)=E_{r-1-t}^-\\
  L_t,\ U_{r-1-t} & P(t+1,r)=C_{r-1-t}^+ & P(0,r-t)=C_{r-t}^-
 \end{array}
\]
with the same convention for ends. In particular the two
joins at the common diagonal use opposite ends. We have one
chain
\[
       C_r,\ C_{r-1},\ldots,C_1,\ C_0=E_0,\ E_1,\ldots,E_r.
\]

Only the ladder $A_0,A'_0$ in diamond 0 remains. For a path,
absorb it and extend the singletons $P(0,r),P(r,0)$ to
$(0,r-1),(r-1,0)$. We could equally use $(s,3r),(3r,s)$.
All four corners are free since their central pairs include
the singletons, which used no diagonal.

For a cycle the ladder must connect $L_0$ to $R_{r-1}$,
whose exits are the two singletons. The two ladder ends
have the same colour, so a path between them cannot use all
$4r$ sites. Write $a_z,b_z$ for the sites of $A_0,A'_0$.
Zigzag across the ladder in groups
\[
 b_z,\ a_z,\ a_{z+1},\ b_{z+1}
 \qquad(z=0,2,\ldots,2r-4),
\]
then take $b_{2r-2},a_{2r-2},a_{2r-1}$. Only $b_{2r-1}$,
the physical side square $(2r,3r)$, is missing.

There are $2r+1$ central paths, using $(r+1)^2-(2r+1)=r^2$
intervening corners. The open path has two more corners and
all side squares, for $B-2r+1$ visits. The cycle omits the
one side square and has $B-2r-2$ visits. This completes
Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:sets}
On the square, longest cycles realise at least $2^{r^2}$
distinct sets of visited squares. There is an ordered pair
of endpoints for which longest paths do the same.
\end{corollary}

\begin{proof}
For the zebra on $7\times n$, $n\ge16$, switches in individual
columns give distinct optimal sets with the same ordered
endpoints~\cite[Theorem~2 and Section~5]{seven}.
Here we fix the path endpoints and switch corners. Each central diagonal used has
two choices, interchangeable unless one is an endpoint.
The pairs are disjoint, so the visited set records every switch. For even $r$ all $r^2$ switches are free,
as the path endpoints adjoin singletons. For odd $r$ the
cycle has $r(r+1)$ free switches. On the path, keep the
last diagonals of $E_0$ and $C_{q-1}$ unchanged, since
their alternative corners are the two endpoints. This
leaves $r(r+1)-2\ge r^2$ switches.
\end{proof}

\subsection{The ten- and thirteen-row squares}\label{sec:sexample}

\begin{example}\label{ex:squares}
At $r=3$ the centre has 16 squares and the sides have 48.
There is room for 12 internal corner visits, so the target
lengths are 76 and 78. Follow the cycle from $(3,3)$ in
Appendix~\ref{sec:words}. The first seven visits along $C_0$ are
\[
 (3,3),\ (0,7),\ (4,4),\ (1,0),\ (5,3),\ (2,7),\ (6,4).
\]
From $(6,4)$ move to $T_1$ of diamond 1, the side square
$(3,8)$ at visit 8 in Figure~\ref{fig:squares}. Visits 8 through 25
connect $C_0$ to $E_0$, and 52 through 57 connect $C_1$ to $E_1$.
Restoring the two edges $8$--$21$ and $9$--$20$ in place of
$8$--$9$ and $20$--$21$ would detach the ladder, visits 9 through 20.

\begin{center}
\begin{minipage}[t]{.48\linewidth}\centering
\small\textbf{Parallel rows}\quad$\chi=1$\par\smallskip
\setlength{\unitlength}{1pt}\begin{picture}(204,184)
\qbezier(70,150)(63,157)(56,164)
\qbezier(44,164)(37,157)(30,150)
\qbezier(30,138)(37,131)(44,124)
\qbezier(56,112)(63,105)(70,98)
\qbezier(82,86)(89,79)(96,72)
\qbezier(108,60)(115,53)(122,46)
\qbezier(134,34)(141,27)(148,20)
\qbezier(160,20)(167,27)(174,34)
\qbezier(174,46)(167,53)(160,60)
\qbezier(148,72)(141,79)(134,86)
\qbezier(122,98)(115,105)(108,112)
\qbezier(134,150)(141,157)(148,164)
\qbezier(160,164)(167,157)(174,150)
\qbezier(174,138)(167,131)(160,124)
\qbezier(160,112)(167,105)(174,98)
\qbezier(96,20)(89,27)(82,34)
\qbezier(70,34)(63,27)(56,20)
\qbezier(44,20)(37,27)(30,34)
\qbezier(30,46)(37,53)(44,60)
\qbezier(44,72)(37,79)(30,86)
\linethickness{1.15pt}
\qbezier(96,164)(89,157)(82,150)
\qbezier(108,124)(115,131)(122,138)

\put(102,170){\makebox(0,0){\tagged{8}}}
\put(102,181){\makebox(0,0){$T_1$}}
\put(76,144){\makebox(0,0){\tagged{9}}}
\put(50,170){\makebox(0,0){10}}
\put(24,144){\makebox(0,0){11}}
\put(50,118){\makebox(0,0){12}}
\put(76,92){\makebox(0,0){13}}
\put(102,66){\makebox(0,0){14}}
\put(128,40){\makebox(0,0){15}}
\put(154,14){\makebox(0,0){16}}
\put(180,40){\makebox(0,0){17}}
\put(154,66){\makebox(0,0){18}}
\put(128,92){\makebox(0,0){19}}
\put(102,118){\makebox(0,0){\tagged{20}}}
\put(128,144){\makebox(0,0){\tagged{21}}}
\put(154,170){\makebox(0,0){22}}
\put(180,144){\makebox(0,0){23}}
\put(154,118){\makebox(0,0){24}}
\put(180,92){\makebox(0,0){25}}
\put(196,92){\makebox(0,0){$R_1$}}
\put(102,14){\makebox(0,0){52}}
\put(102,3){\makebox(0,0){$U_1$}}
\put(76,40){\makebox(0,0){53}}
\put(50,14){\makebox(0,0){54}}
\put(24,40){\makebox(0,0){55}}
\put(50,66){\makebox(0,0){56}}
\put(24,92){\makebox(0,0){57}}
\put(8,92){\makebox(0,0){$L_1$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}\centering
\small\textbf{Concentric rings}\quad$\chi=0$\par\smallskip
\setlength{\unitlength}{1pt}\begin{picture}(204,184)
\qbezier(160,20)(167,27)(174,34)
\qbezier(174,46)(167,53)(160,60)
\qbezier(160,72)(167,79)(174,86)
\qbezier(174,98)(167,105)(160,112)
\qbezier(148,112)(141,105)(134,98)
\qbezier(108,60)(115,53)(122,46)
\qbezier(122,34)(115,27)(108,20)
\qbezier(96,20)(89,27)(82,34)
\qbezier(70,34)(63,27)(56,20)
\qbezier(44,20)(37,27)(30,34)
\qbezier(44,164)(37,157)(30,150)
\qbezier(30,138)(37,131)(44,124)
\qbezier(44,112)(37,105)(30,98)
\qbezier(30,86)(37,79)(44,72)
\qbezier(56,72)(63,79)(70,86)
\qbezier(96,124)(89,131)(82,138)
\qbezier(82,150)(89,157)(96,164)
\qbezier(108,164)(115,157)(122,150)
\qbezier(134,150)(141,157)(148,164)
\qbezier(160,164)(167,157)(174,150)
\linethickness{1.15pt}
\qbezier(122,86)(115,79)(108,72)
\qbezier(82,98)(89,105)(96,112)

\put(154,14){\makebox(0,0){33}}
\put(154,3){\makebox(0,0){$U_2$}}
\put(180,40){\makebox(0,0){34}}
\put(154,66){\makebox(0,0){35}}
\put(180,92){\makebox(0,0){36}}
\put(154,118){\makebox(0,0){37}}
\put(128,92){\makebox(0,0){\tagged{38}}}
\put(102,66){\makebox(0,0){\tagged{39}}}
\put(128,40){\makebox(0,0){40}}
\put(102,14){\makebox(0,0){41}}
\put(76,40){\makebox(0,0){42}}
\put(50,14){\makebox(0,0){43}}
\put(24,40){\makebox(0,0){44}}
\put(8,40){\makebox(0,0){$L_2$}}
\put(50,170){\makebox(0,0){65}}
\put(50,181){\makebox(0,0){$T_0$}}
\put(24,144){\makebox(0,0){66}}
\put(50,118){\makebox(0,0){67}}
\put(24,92){\makebox(0,0){68}}
\put(50,66){\makebox(0,0){69}}
\put(76,92){\makebox(0,0){\tagged{70}}}
\put(102,118){\makebox(0,0){\tagged{71}}}
\put(76,144){\makebox(0,0){72}}
\put(102,170){\makebox(0,0){73}}
\put(128,144){\makebox(0,0){74}}
\put(154,170){\makebox(0,0){75}}
\put(180,144){\makebox(0,0){76}}
\put(196,144){\makebox(0,0){$R_0$}}
\end{picture}
\end{minipage}
\figtitle{fig:squares}{The side squares on $10\times10$. Numbers are visits in the
76-cycle in Appendix~\ref{sec:words}. Bold pairs joined by thick edges show
the ladder splice on the left and the innermost pairing on the right.}
\end{center}

Diamond 0 joins $E_1$ to $C_0$ through visits 65--76 and
$E_0$ to $C_1$ through 33--44. Its innermost four ports
in clockwise order are visits $71,38,39,70$. There was one
outer ring, so the required pairing here is $30,12$ in port
numbers. Using $01,23$ instead would replace $70$--$71$
and $38$--$39$ by $71$--$38$ and $39$--$70$. Both new jumps
are legal. Yet visits 39 through 70 would form one cycle
and the remaining visits another, of lengths 32 and 44.
The single-path version of this diamond leaves room to
extend the central ends by $(7,9)$ and $(9,2)$, giving 78.

At $r=4$, the 52 odd central and side squares and at most
eight internal odd corners give 120 visits on a cycle and
123 on a path. The 120-cycle starts at $P(0,0)$ and
follows $C_0,C_1,\ldots,C_4$. These paths use $9+7+5+3+1=25$
visits with their corners, and their joins add $2+6+10+14=32$.
So the ladder begins at visit 58 with $b_0$.
Visits 69--73, beginning at $b_5$, are
\[
                 (7,11),\ (12,7),\ (7,3),\ (3,8),\ (8,4).
\]
The first four finish the ladder. Its omitted site $(8,12)$
is a jump from $(3,8)$ but cannot reach $(8,4)$. The global
count in Section~\ref{sec:scount} rules out any longer cycle,
regardless of how the ladder is used.
\end{example}

\appendix
\section{The six exceptions and the worked examples}\label{sec:words}

The first six paths attain $B$ at $n=3r+3$. In family 0
they use exactly the $\lceil(r-2)/2\rceil$ entering pairs
required by Lemma~\ref{lem:corners}. On $13\times15$ only the
top left corner supplies a pair. In Figure~\ref{fig:corner}
these edges are $ZV_{12}$ at visits 36--37 and $H_{12}A$
at 48--49. Joining $ZA$ and $V_{12}H_{12}$ instead cuts off
visits 37--48 as a cycle.

Next come the path and cycle in Example~\ref{ex:ten} and the directed example
following Theorem~\ref{thm:order}. The final four walks are the square
examples of Section~\ref{sec:sexample}. Each heading gives the step, width, kind of walk, start
$(y,x)$ and number of visits. Read the digits in order,
ignoring spaces and line breaks. A digit $4a+2b+c$, with
$a,b,c\in\{0,1\}$, adds
\[
             \big((-1)^b(r+a),\ (-1)^c(r+1-a)\big)
\]
to the current row and column. The first square counts
as a visit. Check after each addition that the new square
is on the board and has not occurred before. The formula
ensures every step is legal. For each cycle also check that
the last and first squares are a jump apart. Thus the lists
can be checked without any path search.

\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=3,\ n=12$,\ path from $(7,9)$,\ 96 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
31624533 40275072 51707250 61720532 43413606 10731460 71061631 42350724 53641360\\
17604316 46315224 5370526\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=4,\ n=15$,\ path from $(0,11)$,\ 150 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
51646315 25264533 40275705 27502610 71725427 50671461 72052532 43413616 16407073\\
14607106 71463142 35072453 64136017 60172057 20572453 24537025 07616107 25073542\\
35426\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=5,\ n=18$,\ path from $(4,14)$,\ 216 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
51643641 37006751 60671520 75243525 22517600 71725423 50271605 27106314 61720572\\
05324532 41324136 41360176 16407073 14607106 71063146 31423542 75061720 53245364\\
13646135 07601760 17205720 57205370 52705207 35423546 16341664 53245370 5270526\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=6,\ n=21$,\ path from $(16,1)$,\ 294 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
27052701 67016341 64631525 26453245 33402757 05270527 50261176 40707172 54235076\\
05724536 43502750 67106714 63146172 05720525 32453243 41364136 01360176 16407073\\
14607106 71067146 31463142 35423502 75067143 60172057 24532453 64136413 60176017\\
60172057 20572057 24532453 24537025 07250761 07614343 61076107 25072507 35423542\\
35426\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=8,\ n=27$,\ path from $(20,1)$,\ 486 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
27070523 43452705 27016701 67016341 63416463 15252645 32453526 45334027 57052705\\
27052750 26117640 71764070 71725423 54235076 01760572 05346354 27506705 32453641\\
36435027 50275067 10671063 10631463 14617205 72057205 32053245 32453243 41364136\\
41360136 01760176 16407073 14607106 71067106 71463146 31463142 35423542 35027502\\
75067106 71463142 35072453 64136017 60172057 20572453 24532453 64136413 64136017\\
60176017 60172057 20572057 20572453 24532453 24537025 07250725 07610761 07614361\\
43252543 61436107 61076107 25072507 25073542 35423542 35426\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=10,\ n=33$,\ path from $(24,1)$,\ 726 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
27070527 05234523 41616345 23452705 27052701 67016701 67016341 63416341 64631525\\
26453245 35264535 26453340 27570527 05270527 05275026 11764071 76407176 40707172\\
54235423 54235076 01760176 05720572 05346314 63542354 27502716 41760572 45271067\\
05324532 41324136 41364350 27502750 27102710 67106710 63106314 63146314 61720572\\
05720572 05320532 45324532 45324132 41364136 41364136 01360176 01760176 16407073\\
14607106 71067106 71067146 31463146 31463142 35423542 35423502 75027502 75067106\\
71067146 31463142 35423502 75067143 60172057 24532453 64136413 60176017 60172057\\
20572057 24532453 24532453 64136413 64136413 60176017 60176017 60172057 20572057\\
20572057 24532453 24532453 24537025 07250725 07250761 07610761 07614361 43614325\\
43250707 25432543 61436143 61076107 61076107 25072507 25072507 35423542 35423542\\
35426\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=3,\ n=13$,\ path from $(7,3)$,\ 104 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
62525257 57070063 13442527 50616163 14343462 57507606 13100271 16164643 43437502\\
07176146 43752525 02707071 4634355\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=3,\ n=13$,\ cycle from $(3,0)$,\ 102 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
46252525 75707006 31344252 75061616 31434346 25750760 61071161 64643434 37502071\\
76146437 52525027 07071463 43552\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=4,\ n=19$,\ path from $(9,4)$,\ 190 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
20631343 46461613 14343250 27502750 27502341 36413641 36413640 27116641 61631434\\
36464161 63134346 46161310 64136413 61070720 25257570 70205317 20252575 70707046\\
31463146 31464634 52527575 07072052 52755264 13641\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=3,\ n=10$,\ path from $(7,9)$,\ 78 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
73461344 67143252 41616172 01617061 46314235 07245364 13601760 17025707 54275225\\
34251\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=3,\ n=10$,\ cycle from $(3,3)$,\ 76 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
25342523 14252527 16107245 77025701 06714324 13646170 61164176 43461342 35427017\\
205\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=4,\ n=13$,\ path from $(0,3)$,\ 123 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
01641764 17641764 61164176 41764616 11641764 61616116 46161616 14616161 61467146\\
16161467 14671432 52524161 61617201 61467146 71467146 17\\
\end{tabular}\par}\end{samepage}
\begin{samepage}\par\smallskip\noindent{\small\bfseries $r=4,\ n=13$,\ cycle from $(4,4)$,\ 120 visits}\par\nobreak
{\small\ttfamily\noindent\begin{tabular}{@{}l@{}}
25252525 75225252 57542752 25257542 75427522 57542754 27542752 57245724 57245725\\
25724572 45724572 52572457 24572525 25724572 5252525\\
\end{tabular}\par}\end{samepage}

\paragraph{An endpoint check.}
The first list, for $10\times12$, illustrates the boundary issue in
Section~\ref{sec:slots}. Refer to squares by visit number
in that list, inserting two squares by coordinates.
The order
\[
 31,30,\ldots,8,\ (1,1),\ 2,7,6,5,4,\ (0,0),\ 32,33,\ldots,96
\]
is another path of 96 visits. It starts at $(7,7)=V_{0,4}$
in family 0, a boundary site. It has the same entries into
the inner square, from $(4,1)$ to $(1,5)$ and $(7,5)$ to
$(4,9)$ when read from outside to inside. This is why the
count in~\eqref{eq:four} uses only the interior sites.

\newpage
\section*{Concluding remarks}
For fixed $r$ a longest path eventually covers the fraction
$2(r+1)/(3r+1)$ of the board. A longest cycle falls short of
this by $2/(Hn)$ whenever $n>H$.

On the square, reversing a longest path gives either starting
colour for odd $r$. For even $r$ every longest path starts at odd
sum by Section~\ref{sec:scount}. If only the starting colour
is prescribed, an even-sum start costs exactly one visit.
Deleting the first square suffices. On $13\times13$ the
odd-sum square $(4,1)$ cannot start a longest path, since
it lies outside the corners.

At $D=2$ we do not classify all possible direct jumps.
On $13\times15$ a direct jump at length $B$ cannot use
column zero. In the second list of Appendix~\ref{sec:words},
$(9,0)\to(5,5)$ at visits 9 and 10 is an ordinary move.
The direct jump $(4,8)\to(8,13)$ leaves at visit 76.

\section*{Verification}
Lean~4.36.0 verifies Theorems~\ref{thm:main} and~\ref{thm:order}
(\path{Statement.lean}, proofs in \path{formal/}).
\path{Thin.uniform} gives both maxima in either orientation.
\path{Thin.split_lengths} forces a unique direct jump and
its departure visit at length $B$. For $D\ge3$, \mbox{\texttt{Thin.rectangle\_positions}}
gives the ordered jump criterion. From the same proofs,
\path{Compare.all} recovers the table and this criterion on
$H$ rows using absolute coordinate differences.

On the square, \path{Thin.many_squares} proves
Corollary~\ref{cor:sets}, and \path{Thin.Square.start_even}
gives the cost of an even-sum start for even $r$.
For the strip blocks, \path{formal/OddBlock.lean} constructs
the odd sweep and \path{formal/Blocks.lean} extends it to
even widths. Some constructions differ. For the single path in
Section~\ref{sec:diamond}, \path{formal/Concentric.lean}
uses a reversed and rotated spanning path.

We compared all thirteen printed walks with
\path{checks/paths.txt} and \path{checks/squares.txt}.
The first six also match the witnesses in \path{Thin.bonus}
visit for visit. Run \mbox{\texttt{python3 checks/check.py}}
and \mbox{\texttt{python3 checks/squarecheck.py}} on the data files
to test both directions, cycle closure, jump positions and corner switches.

\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/consecutive-leaper-paths-v1.0.0}
\par\smallskip\noindent{\small\hfill\ttfamily\href{\releaseurl}{\releaseurl}\hfill\null\par}

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, wrote the Lean formalization and
checking programs, ran the checks and drafted the paper.
Gemini Neon reviewed the mathematics and presentation.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}